\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{etoolbox}

\makeatletter
\patchcmd{\maketitle}{\@fnsymbol}{\@alph}{}{}
\makeatother
\usepackage[hidelinks]{hyperref}
\AtBeginEnvironment{thebibliography}{\small}
\apptocmd{\thebibliography}{\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}}{}{}

\title{Morita equivalent principal blocks\\ with no basic Morita equivalence}
\author{Cesare Giulio Ardito\thanks{Department of Mathematics,
University of Manchester, Manchester, M13 9PL, United Kingdom.
Email: cesaregiulio.ardito@manchester.ac.uk}}
\date{}

\hypersetup{
  pdftitle={Morita equivalent principal blocks with no basic Morita equivalence},
  pdfauthor={Cesare Giulio Ardito}
}

\newtheorem*{theorem}{Theorem}

\newcommand{\OO}{\mathcal{O}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\F}{\mathbb{F}}
\DeclareMathOperator{\Pic}{Pic}
\newcommand{\PSL}{\mathrm{PSL}_2}
\newcommand{\PGL}{\mathrm{PGL}_2}

\begin{document}
\maketitle \vspace{-2em}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\begin{abstract}
The principal $2$-blocks of $S_6$ and of the extension of $\PSL(25)$ by its field automorphism are Morita equivalent over a complete discrete
valuation ring, but admit no basic Morita equivalence. This disproves a conjecture of Marchi and gives an example of a block $b$ with $\Pic(b) \neq \mathcal{E}(b)$. 
\end{abstract}

In the following let $\cO$ be a complete discrete valuation ring of characteristic $0$, with field of fractions $K$ also of characteristic $0$ and residue field $k$, an algebraically closed field of characteristic $p$. We assume that $K$ is large enough for all finite groups considered in this paper. This setup is usually called in the literature a $p$-modular system.

Recall that two block algebras $A$ and $B$ are Morita equivalent if there is an equivalence between their module categories. More explicitly, there is an $A$-$B$-bimodule $M$ and a $B$-$A$-bimodule $N$ such that $M\otimes_B N \cong A$ and $N\otimes_A M \cong B$. A Morita equivalence of blocks over $\OO$ is called \emph{basic} if it is induced by a bimodule with endopermutation source. 

The Picard group of a block $b$ is the group of isomorphism classes of $b$-$b$-bimodules that induce a self-Morita equivalence of $b$. Following \cite{BKL}, we denote by $\mathcal{E}(b)$ the subgroup of $\Pic(b)$ consisting of classes of bimodules with endopermutation source.

Basic Morita equivalences are, in general, stronger than standard Morita equivalences in modular representation theory. Indeed, as summarised for example in \cite{ar10}, a basic Morita equivalence between two blocks preserves the isomorphism type of the defect group, the inertial quotient and its action and the fusion system of the block, allowing us to recover much more information about the underlying groups and making many arguments much easier.

The question of whether $\Pic(b)=\mathcal{E}(b)$ for every block $b$ was raised, for instance, by Eaton and Livesey \cite{ELPic} and explicitly stated as a conjecture by Marchi \cite{MarchiTI}. Moreover, in his PhD thesis, Marchi proves that this conjecture is equivalent to the conjecture that every Morita equivalence of blocks is basic \cite[Conjectures~1.6.13 and~1.6.15, Proposition~1.6.18]{Marchi}. For blocks with normal defect groups in odd characteristic, Livesey and Marchi \cite{LM} proved the stronger statement that every element of the Picard group has linear source. In this note, we give a counterexample to both conjectures.\\

\noindent From now on let $p=2$. Consider the groups
\[
 G=S_6,\qquad H=\PSL(25)\rtimes\langle f\rangle,
\]
where $f$ is a field automorphism which acts by raising matrix entries to the power of $5$. Note that, for both groups, the Sylow $2$-subgroup is isomorphic to $D_8 \times C_2$.

\begin{theorem}
The principal blocks $B$ of $\OO G$ and $B'$ of $\OO H$ are Morita equivalent, but admit no basic Morita equivalence.
\end{theorem}
\begin{proof}
Let $s=(56)$. Since an outer automorphism of $S_6$ interchanges transpositions and triple transpositions, $C_G(x)\cong C_G(s)\cong
S_4\times C_2$ for every involution $x\in G\setminus A_6$. Also, $C_H(f)=\PGL(5)\times\langle f\rangle\cong S_5\times C_2$.
Indeed, scaling a nonzero entry to $1$ shows that a projective matrix fixed by $f$ is defined over $\F_5$, and every element of $\F_5^\times$ is a square in $\F_{25}^\times$. In particular $|f^H|=65$.

Suppose that a basic Morita equivalence exists. By \cite[Lemma~7.6]{Puig}, it identifies the defect groups of the two blocks, and hence identifies a Sylow $2$-subgroup of $H$ containing $f$ with a Sylow $2$-subgroup of $G$. Write $x$ for the image of $f$ under this map. By \cite[Theorem~4.2]{Huang} applied to $\langle f\rangle$ and Brauer's Third Main Theorem, the principal blocks of $kC_H(f)$ and $kC_G(x)$ are Morita equivalent. The principal blocks of $kC_H(f)$ and $kC_G(s)$ have Cartan matrices
\[
 2\begin{pmatrix}8&4\\4&3\end{pmatrix}
 \qquad\text{and}\qquad
 2\begin{pmatrix}4&2\\2&3\end{pmatrix},
\]
respectively, by \cite[Corollary~8.1(e),(f)]{KL} applied to $S_5\cong\PGL(5)$ and $S_4\cong\PGL(3)$ or by direct computation, with the factor $2$ coming from $C_2$. If $x\notin A_6$, these matrices would agree (up to simultaneous permutation of rows and columns), but their traces differ. Hence $x$ must be a double transposition. But then $C_G(x)$ would be a $2$-group, so its principal block would have one simple module. However, the principal block of $kC_H(f)$ has two simple modules, a contradiction. So $B$ and $B'$ cannot be basic Morita equivalent.\\

\medskip
It remains to show that $B$ and $B'$ are Morita equivalent. Let $b$ and $b'$ be the principal blocks of $\OO A_6 \subset \cO G$ and $\OO\PSL(25) \subset \cO H$, respectively. Since $A_6\cong\PSL(9)$ and $(9-1)_2=(25-1)_2=8$, \cite[Proposition~5.2]{KL} gives a splendid Morita equivalence between the principal blocks over $k$, which lifts to $\OO$ by \cite[Theorem~1.13(a)]{KeL}. We use \cite[Theorem~3.4(a)]{Marcus} to extend a suitable Morita equivalence between $b$ and $b'$ to one between $B$ and~$B'$, following the approach of Eaton and Livesey in the proofs of \cite[Theorem~2.15]{EL3} and \cite[Theorem~4.2]{EL4}.

Since both subgroups have index two, we have $e_B=e_b$ and $e_{B'}=e_{b'}$ by \cite[Proposition~6.8.11]{Lin}. Put
\[
 z=e_b\sum_{g\in s^G}g,\qquad z'=e_{b'}\sum_{h\in f^H}h.
\]
Since $|s^G|=15$ and $|f^H|=65$, the elements $z$ and $z'$ act on the respective trivial modules as multiplication by $15$ and $65$, both of which are units in $\OO$. Therefore, since the block centres are local, $z$ and $z'$ are central units. Hence
\[
 B=b\oplus bs=b\oplus bz,\qquad B'=b'\oplus b'f=b'\oplus b'z'.
\]
In particular, $Z(b)\subseteq Z(B)$ and $Z(b')\subseteq Z(B')$.\\

For the ordinary irreducible characters of $b$ and $b'$, we list the degrees and the row sums of the decomposition matrices, obtained from \cite[Corollary~8.1(c)]{KL}, together with the central character values on $z^2$ and $(z')^2$, computed directly from the ordinary character tables of $G$ and $H$ \cite{Atlas}, \cite{Dec}.
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{r|ccccc}
 \text{degrees in }b  &1&9&5&5&10\\
 \text{degrees in }b' &1&25&13&13&26\\
 \text{row sums} &1&3&2&2&4\\ \hline
 z^2    &15^2&5^2&9^2&3^2&3^2\\
 (z')^2 &65^2&13^2&25^2&5^2&15^2
\end{array}.
\]

We fix a Morita equivalence between $b$ and $b'$ that pairs the characters in each column. Note that this is possible since row sums are preserved by Morita equivalences and since the two characters of degree $5$ are conjugate under $\operatorname{Aut}(A_6)$ \cite{Atlas}.

We identify $Z(b)=Z(b')=Z$ via this Morita equivalence, and regard $Z$ as a subring of $K^5$ via the central characters. We claim that there exists $r\in Z^\times$ such that $(rz)^2=(z')^2$. Indeed, let
\[
 r=\left(-\frac{13}{3},\frac{13}{5},\frac{25}{9},-\frac53,5\right).
\]
We show that $r\in Z$. Let $\chi_1,\ldots,\chi_5$ be the ordinary irreducible characters of $b$ in the order shown, and let $e_1,\ldots,e_5$ be the corresponding primitive central idempotents of $Kb$. Since, from the primitive central idempotents formula,
\[
 e_i=\frac{\chi_i(1)}{360}\sum_{g\in A_6}\chi_i(g^{-1})g
\]
and $360=8\cdot45$ with $45\in\OO^\times$, we have $8e_i\in Z$ for all $i$. For the last character, $4\chi_5(1)/360=4\cdot10/360=1/9$,
so actually  $4e_5\in Z$. As $e_b=e_1+\cdots+e_5$, we obtain
\[
 r=e_b-\frac23(8e_1)+\frac15(8e_2)+\frac29(8e_3)
 -\frac13(8e_4)+4e_5\in Z.
\]

Then
\[
 (rz)^2=(65^2,13^2,25^2,5^2,15^2)=(z')^2,
\]
so $r^2$ is a unit, so $r$ is also a unit.\\

Let $M$ be a $b$-$b'$-bimodule inducing the chosen Morita equivalence. Consider the diagonal subalgebra
\[
 (b\otimes_{\OO}(b')^{\mathrm{op}})
 \oplus (bz\otimes_{\OO}(b'z')^{\mathrm{op}})
\]
of $B\otimes_{\OO}(B')^{\mathrm{op}}$. Since $bz=bz^{-1}$, the central unit $z^{-1}\otimes(z')^{\mathrm{op}}$ identifies the two summands as bimodules over the first. The square of this unit acts on $M$ as multiplication by $r^2$, since
\[
 z^{-2}m(z')^2=z^{-2}(rz)^2m=r^2m
 \qquad\text{for all }m\in M.
\]
It follows that the action of $b\otimes_{\OO}(b')^{\mathrm{op}}$ on $M$ extends to the diagonal subalgebra by letting $z^{-1}\otimes(z')^{\mathrm{op}}$ act as multiplication by $r$.

So $M$ is invariant and extends to the diagonal subalgebra: by \cite[Theorem~3.4(a)]{Marcus} then $B\otimes_b M$ induces a $C_2$-graded Morita equivalence between $B$ and $B'$. We are done.\\
\end{proof}
\medskip
Let $C=B\otimes_{\OO}B'$ be the principal block of $\OO[G\times H]$, and let $X=B\otimes_b M$ be the $B$-$B'$-bimodule constructed above. Since its $\OO$-dual $X^\vee$ induces the inverse Morita equivalence, the bimodule $X\otimes_{\OO}X^\vee$ induces a Morita self-equivalence of $C$ upon interchanging the factors in the right action. Explicitly,
\[
 (a\otimes a')(x\otimes y)(c\otimes c')
 =axc'\otimes a'yc
\]
for $a,c\in B$, $a',c'\in B'$, $x\in X$ and $y\in X^\vee$.

As in the proof of \cite[Proposition~1.6.18]{Marchi}, if this bimodule had endopermutation source, then so would $X$, a contradiction. Hence, the block $C$ is such that $\mathcal E(C)\neq\Pic(C)$.\\

\medskip
\noindent\textbf{Remark.}
We do not include this computation in the paper, but we mention that, computing the vertices of the simple modules using Higman's criterion, one finds that all three simple modules of $B$ have vertex $D_8\times C_2$, whereas the two nontrivial simple modules of $B'$ have vertex $C_2^3$. Basic Morita equivalences are known to preserve vertices of simple modules up to isomorphism, as follows from \cite[Lemma~8.2]{KeL} and Mackey decomposition applied to the equivalence and its inverse.
This shows that the number of simple modules having a defect group as a vertex is not preserved by Morita equivalences over $\OO$, and provides an alternative way of distinguishing the two blocks up to basic Morita equivalence.
\medskip

\noindent\textbf{Formalisation in Lean.}
A conditional formalisation of the theorem in Lean~4, written by GPT 6.3 Astra (Pro), is available on \href{https://prove2.me/anonymous/anon_5a14afcdb126c63ffcdff797b57a404e7be9af91f3a516404f23f0957a3b95eb}{Prove2Me} and attached to the Hexagon submission of this paper. In order to minimise the number of results left unformalised, the proof differs somewhat from the one presented here.

The non-existence of a basic Morita equivalence is proved in full, without using the results of Puig and Huang. We prove directly the weaker statement that, if a basic Morita equivalence existed, then
\[
 B_0(kC_H(f))\cong e\operatorname{Mat}_n(kC_G(x))e
\]
for some involution $x\in G$, some positive integer $n$ and some idempotent $e$. This suffices, since $kC_G(x)$ has at most two simple modules but the right hand side algebra has exactly two, forcing $e$ to be full.
The required Cartan matrices are computed in Lean.

The existence of a Morita equivalence depends on assuming the existence of a trivial source Morita equivalence between the reductions of $b$ and $b'$ provided in \cite[Proposition~5.2]{KL}, from the lifting result in \cite[Theorem~1.13(a)]{KeL} and from knowing the ordinary character degrees of $b$ and $b'$ again from \cite[Corollary~8.1(c)]{KL}, together with standard properties of the corresponding representations, central characters and regular characters.  The extension of the Morita equivalence is constructed directly, without appealing to Marcus's theorem.

\medskip\medskip

\noindent\textbf{Statement on the use of generative AI.}
The counterexample presented in this paper was discovered in a conversation between the author and OpenAI's GPT-6.3 Astra (Ultra) on 12 December 2026 (its second day of public availability), originally aimed at finding a proof of Marchi's conjecture. Its predecessors, in similar exercises, had failed to discover it.

In subsequent interactions with the model, the author revised and simplified the argument to make it more accessible to the reader. The author takes full responsibility, but certainly not full credit, for the mathematical content of this paper. While, on this occasion, the human contribution to the result is nonzero, the author has little doubt that similar, or better, counterexamples would be discovered independently by other mathematicians asking the model about Marchi's conjecture. 

In this new era of mathematics, one may wonder whether there is still any point in writing up such results and posting them on preprint servers. The author does not have a definitive answer to this question. For the time being, however, they believe that if a question is on the record, its answer ought to be on the record too, if only to contribute to the body of mathematical knowledge on which future generations of models will draw.

\end{document}